\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.04in,headheight=14pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\usepackage{fancyhdr}
\usepackage{tikz}
\definecolor{ink}{HTML}{162A3D}
\definecolor{accent}{HTML}{006763}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={The worst-case final gradient norm of fixed-step gradient descent},
 pdfauthor={Suhanraj Thirumal}, pdfsubject={A proof of Taylor--Hendrickx--Glineur Conjecture 3}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\nn}[1]{\lVert #1\rVert}

\newcommand{\HH}{\mathcal H}
\newcommand{\FF}{\mathcal F}

\newcommand{\hp}{\widehat p}
\newcommand{\hr}{\widehat r}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\bfseries\color{accent} RESEARCH NOTE\hfill 16 DECEMBER 2026}\par
\vspace{0.45em}\hrule height 0.75pt
\vspace{1.05em}
\noindent{\LARGE\bfseries\color{ink}The worst-case final gradient norm\\[3pt]of fixed-step gradient descent\par}
\vspace{0.55em}
\noindent{\large A proof of Taylor--Hendrickx--Glineur's Conjecture 3\par}
\smallskip
\noindent Suhanraj Thirumal \quad {\small\href{https://orcid.org/0009-0000-6586-3171}{ORCID 0009-0000-6586-3171}}
\par\medskip
\noindent\textbf{Abstract.}
We determine the exact worst-case final gradient norm of fixed-step gradient descent given the initial distance to a minimizer. The result holds for every horizon, every normalized step in $[0,2]$ and every ratio of strong convexity to smoothness in $[0,1]$. An interpolation certificate at the crossing of two scalar rates extends to both branches by relaxing one curvature bound. Up to the crossing, a one-dimensional example matches both the final function gap and the gradient norm of any run. We classify the maximizing runs, prove sharp square-root stability and determine where a run fixes the objective.

\section{The exact curve}\label{sec:target}
Throughout take $d\ge1$, $0<L<\infty$, $0\le\mu\le L$, $\kappa=\mu/L$ and $R\ge0$. Write $\FF_{\mu,L}$ for differentiable $\mu$-strongly convex functions on $\R^d$ whose gradient is $L$-Lipschitz. For a minimizer $x_*$, consider
\[
   \nn{x_0-x_*}\le R,\qquad
   x_{i+1}=x_i-\frac hL\nabla f(x_i),\quad 0\le i<N .
\]
Write $f_*=f(x_*)$ and use the Euclidean norm. Put $p=1-\kappa h$, $r=h-1$ and
\begin{equation}\label{eq:poly}
 G_N(p)=\sum_{i=0}^{N-1}p^i,\qquad
 P_N=\frac{p^N}{p^N+hG_N(p)},\qquad
 \Gamma_N=\max\{P_N,|r|^N\}.
\end{equation}
An empty sum is zero and zeroth powers are one. Appendix~\ref{sec:domain} relates this class to \cite[Def.~1]{THG}. We also include $\mu=L$.

\begin{theorem}[Conjecture 3 of \cite{THG}]\label{thm:main}
For every $N\ge0$, $0\le h\le2$ and every fixed $d\ge1$,
\begin{equation}\label{eq:main}
 \max_{\substack{f\in\FF_{\mu,L},\ x_*\in\arg\min f\\ x_0\in\R^d,\ \nn{x_0-x_*}\le R}}\,
        \nn{\nabla f(x_N)}= LR \Gamma_N.
\end{equation}
One dimension suffices. The same result holds in any nonzero real Hilbert space.
\end{theorem}

\vspace{0.35em}
\noindent\begin{minipage}{\linewidth}
\centering
\begingroup\tikzset{every picture/.style={scale=.94}}% Generated by src/figure.py, N=3, kappa=1/4. No SDP data.
\begin{tikzpicture}[x=1pt,y=1pt,font=\footnotesize,>=stealth,
   every node/.style={inner sep=1.4pt},line join=round,line cap=round]
\definecolor{osc}{HTML}{A44820}
\node[anchor=west,text=ink] at (0,130) {\sffamily\bfseries Worst-case factor};
\node[anchor=west,text=ink] at (249,130) {\sffamily\bfseries Equality at the switch};
\draw[ink!17] (22.000,62.000) -- (208.000,62.000);
\node[left=1.5pt,text=ink!85] at (22.000,62.000) {$0.5$};
\draw[ink!17] (22.000,108.000) -- (208.000,108.000);
\node[left=1.5pt,text=ink!85] at (22.000,108.000) {$1$};
\node[below=1pt,text=ink!85] at (22.000,16.000) {$0$};
\node[below=1pt,text=ink!85] at (115.000,16.000) {$1$};
\node[below=1pt,text=ink!85] at (208.000,16.000) {$2$};
\draw[ink!50] (22,108) -- (22,16) -- (208,16);
\node[right,text=ink] at (211,16) {$h$};
\draw[accent!65,densely dashed] plot coordinates {
(155.436,23.562) (155.961,23.500) (156.487,23.438) (157.013,23.377) (157.538,23.317) (158.064,23.256) (158.590,23.197)
(159.115,23.137) (159.641,23.078) (160.167,23.020) (160.692,22.962) (161.218,22.905) (161.744,22.847) (162.269,22.791)
(162.795,22.735) (163.320,22.679) (163.846,22.623) (164.372,22.568) (164.897,22.514) (165.423,22.460) (165.949,22.406)
(166.474,22.353) (167.000,22.300) (167.526,22.247) (168.051,22.195) (168.577,22.143) (169.103,22.092) (169.628,22.041)
(170.154,21.990) (170.679,21.940) (171.205,21.890) (171.731,21.840) (172.256,21.791) (172.782,21.743) (173.308,21.694)
(173.833,21.646) (174.359,21.598) (174.885,21.551) (175.410,21.504) (175.936,21.457) (176.461,21.411) (176.987,21.365)
(177.513,21.319) (178.038,21.274) (178.564,21.229) (179.090,21.185) (179.615,21.140) (180.141,21.096) (180.667,21.053)
(181.192,21.009) (181.718,20.966) (182.244,20.923) (182.769,20.881) (183.295,20.839) (183.820,20.797) (184.346,20.756)
(184.872,20.715) (185.397,20.674) (185.923,20.633) (186.449,20.593) (186.974,20.553) (187.500,20.513) (188.026,20.474)
(188.551,20.435) (189.077,20.396) (189.603,20.357) (190.128,20.319) (190.654,20.281) (191.179,20.243) (191.705,20.206)
(192.231,20.169) (192.756,20.132) (193.282,20.095) (193.808,20.059) (194.333,20.023) (194.859,19.987) (195.385,19.952)
(195.910,19.916) (196.436,19.881) (196.962,19.847) (197.487,19.812) (198.013,19.778) (198.538,19.744) (199.064,19.710)
(199.590,19.676) (200.115,19.643) (200.641,19.610) (201.167,19.577) (201.692,19.545) (202.218,19.513) (202.744,19.480)
(203.269,19.449) (203.795,19.417) (204.321,19.386) (204.846,19.354) (205.372,19.324) (205.897,19.293) (206.423,19.262)
(206.949,19.232) (207.474,19.202) (208.000,19.172)
};
\draw[osc!65,densely dashed] plot coordinates {
(22.000,108.000) (23.334,104.097) (24.669,100.305) (26.003,96.624) (27.337,93.052) (28.672,89.586) (30.006,86.227)
(31.341,82.971) (32.675,79.817) (34.009,76.764) (35.344,73.810) (36.678,70.953) (38.012,68.192) (39.347,65.525)
(40.681,62.950) (42.015,60.467) (43.350,58.072) (44.684,55.765) (46.018,53.544) (47.353,51.407) (48.687,49.353)
(50.022,47.380) (51.356,45.486) (52.690,43.670) (54.025,41.930) (55.359,40.265) (56.693,38.672) (58.028,37.151)
(59.362,35.699) (60.696,34.316) (62.031,32.999) (63.365,31.746) (64.699,30.556) (66.034,29.429) (67.368,28.360)
(68.703,27.350) (70.037,26.397) (71.371,25.499) (72.706,24.653) (74.040,23.860) (75.374,23.117) (76.709,22.422)
(78.043,21.773) (79.377,21.170) (80.712,20.611) (82.046,20.093) (83.380,19.616) (84.715,19.177) (86.049,18.775)
(87.384,18.409) (88.718,18.076) (90.052,17.776) (91.387,17.506) (92.721,17.265) (94.055,17.051) (95.390,16.863)
(96.724,16.698) (98.058,16.556) (99.393,16.435) (100.727,16.333) (102.061,16.248) (103.396,16.179) (104.730,16.124)
(106.065,16.082) (107.399,16.050) (108.733,16.028) (110.068,16.014) (111.402,16.005) (112.736,16.001) (114.071,16.000)
(115.405,16.000) (116.739,16.001) (118.074,16.003) (119.408,16.010) (120.743,16.022) (122.077,16.041) (123.411,16.068)
(124.746,16.106) (126.080,16.156) (127.414,16.219) (128.749,16.297) (130.083,16.392) (131.417,16.506) (132.752,16.640)
(134.086,16.795) (135.420,16.974) (136.755,17.178) (138.089,17.408) (139.424,17.666) (140.758,17.955) (142.092,18.274)
(143.427,18.627) (144.761,19.015) (146.095,19.439) (147.430,19.901) (148.764,20.403) (150.098,20.945) (151.433,21.531)
(152.767,22.161) (154.101,22.838) (155.436,23.562)
};
\draw[accent,line width=1.35pt] plot coordinates {
(22.000,108.000) (23.334,104.177) (24.669,100.610) (26.003,97.275) (27.337,94.149) (28.672,91.214) (30.006,88.453)
(31.341,85.851) (32.675,83.394) (34.009,81.072) (35.344,78.873) (36.678,76.788) (38.012,74.808) (39.347,72.927)
(40.681,71.136) (42.015,69.429) (43.350,67.801) (44.684,66.247) (46.018,64.761) (47.353,63.340) (48.687,61.979)
(50.022,60.674) (51.356,59.423) (52.690,58.222) (54.025,57.068) (55.359,55.959) (56.693,54.892) (58.028,53.864)
(59.362,52.875) (60.696,51.921) (62.031,51.001) (63.365,50.113) (64.699,49.255) (66.034,48.427) (67.368,47.626)
(68.703,46.852) (70.037,46.102) (71.371,45.377) (72.706,44.675) (74.040,43.994) (75.374,43.335) (76.709,42.695)
(78.043,42.074) (79.377,41.472) (80.712,40.888) (82.046,40.320) (83.380,39.768) (84.715,39.232) (86.049,38.711)
(87.384,38.204) (88.718,37.711) (90.052,37.232) (91.387,36.765) (92.721,36.310) (94.055,35.867) (95.390,35.436)
(96.724,35.016) (98.058,34.606) (99.393,34.207) (100.727,33.818) (102.061,33.438) (103.396,33.067) (104.730,32.706)
(106.065,32.353) (107.399,32.009) (108.733,31.672) (110.068,31.344) (111.402,31.023) (112.736,30.710) (114.071,30.403)
(115.405,30.104) (116.739,29.812) (118.074,29.526) (119.408,29.246) (120.743,28.973) (122.077,28.705) (123.411,28.443)
(124.746,28.187) (126.080,27.937) (127.414,27.692) (128.749,27.452) (130.083,27.217) (131.417,26.987) (132.752,26.762)
(134.086,26.542) (135.420,26.326) (136.755,26.114) (138.089,25.907) (139.424,25.704) (140.758,25.505) (142.092,25.310)
(143.427,25.119) (144.761,24.932) (146.095,24.749) (147.430,24.569) (148.764,24.393) (150.098,24.220) (151.433,24.051)
(152.767,23.885) (154.101,23.722) (155.436,23.562)
};
\draw[osc,line width=1.35pt] plot coordinates {
(155.436,23.562) (155.961,23.861) (156.487,24.167) (157.013,24.482) (157.538,24.804) (158.064,25.134) (158.590,25.473)
(159.115,25.820) (159.641,26.175) (160.167,26.539) (160.692,26.911) (161.218,27.292) (161.744,27.682) (162.269,28.080)
(162.795,28.488) (163.320,28.904) (163.846,29.330) (164.372,29.765) (164.897,30.209) (165.423,30.663) (165.949,31.126)
(166.474,31.599) (167.000,32.082) (167.526,32.575) (168.051,33.078) (168.577,33.590) (169.103,34.113) (169.628,34.646)
(170.154,35.190) (170.679,35.743) (171.205,36.308) (171.731,36.883) (172.256,37.469) (172.782,38.066) (173.308,38.673)
(173.833,39.292) (174.359,39.922) (174.885,40.563) (175.410,41.216) (175.936,41.880) (176.461,42.555) (176.987,43.242)
(177.513,43.941) (178.038,44.652) (178.564,45.375) (179.090,46.110) (179.615,46.856) (180.141,47.616) (180.667,48.387)
(181.192,49.171) (181.718,49.968) (182.244,50.777) (182.769,51.599) (183.295,52.434) (183.820,53.281) (184.346,54.142)
(184.872,55.016) (185.397,55.903) (185.923,56.804) (186.449,57.718) (186.974,58.645) (187.500,59.587) (188.026,60.541)
(188.551,61.510) (189.077,62.493) (189.603,63.490) (190.128,64.501) (190.654,65.526) (191.179,66.565) (191.705,67.619)
(192.231,68.688) (192.756,69.771) (193.282,70.869) (193.808,71.981) (194.333,73.109) (194.859,74.252) (195.385,75.410)
(195.910,76.583) (196.436,77.771) (196.962,78.975) (197.487,80.195) (198.013,81.430) (198.538,82.680) (199.064,83.947)
(199.590,85.230) (200.115,86.528) (200.641,87.843) (201.167,89.174) (201.692,90.521) (202.218,91.885) (202.744,93.265)
(203.269,94.662) (203.795,96.076) (204.321,97.507) (204.846,98.954) (205.372,100.419) (205.897,101.900) (206.423,103.399)
(206.949,104.915) (207.474,106.449) (208.000,108.000)
};
\node[text=accent] at (84,68) {$P_3$};
\node[text=osc] at (172,86) {$|1-h|^3$};
\draw[ink!50,densely dotted] (155.436,16.000) -- (155.436,23.562);
\fill[ink] (155.436,23.562) circle (2pt);
\node[below=1pt] at (155.436,16.000) {$h_*$};
\draw[ink!20] (235,4) -- (235,133);
\draw[ink!35,->] (251,47) -- (390,47) node[right=1.5pt,text=accent] {$u$};
\draw[ink!35,->] (267,6) -- (267,119) node[left=1pt,text=osc] {$v$};
\fill[ink] (267,47) circle (1.6pt) node[above left=1pt] {$x_*$};
\draw[ink,line width=0.85pt,->,shorten >=2pt] (351.800,110.600) -- (313.882,19.347);
\draw[ink,line width=0.85pt,->,shorten >=2pt] (313.882,19.347) -- (289.565,59.023);
\draw[ink,line width=0.85pt,->,shorten >=2pt] (289.565,59.023) -- (273.970,41.772);
\fill[ink] (351.800,110.600) circle (2.0pt) node[right=2.1pt] {$x_0$};
\fill[ink] (313.882,19.347) circle (2.0pt) node[below right=1.3pt] {$x_1$};
\fill[ink] (289.565,59.023) circle (2.0pt) node[above left=1pt] {$x_2$};
\fill[accent] (273.970,41.772) circle (2.0pt) node[below right=1.6pt] {$x_3$};
\end{tikzpicture}
\endgroup
\par\smallskip
\raggedright\small
\textbf{Figure 1.} For $N=3$, $\kappa=1/4$, the solid curve attains its minimum at $h_*\simeq1.43479$. The right panel combines the examples on perpendicular axes from $x_0=(0.8,0.6)$, as in Section~\ref{sec:eq}.
\end{minipage}
\subsection{The formula and earlier work}\label{sec:prior}
The normalized step is $h$, and $\kappa$ is the reciprocal condition number. For $\kappa>0$ and $p\ne0$, $(1-p)G_N=1-p^N$ shows that $P_N$ is exactly the fraction
$\kappa/(\kappa-1+p^{-N})$ of \cite[\S4.1.3, (11)]{THG}. At $\kappa=0$ it is $1/(1+Nh)$. Formula \eqref{eq:poly} covers $p=0$ too. Its denominator is $1+(p+r)G_N(p)\ge1$ since $p+r=h(1-\kappa)\ge0$ and $G_N(p)\ge0$ on $[-1,1]$. If $p\le0$, then $|p|\le r$ and $P_N\le |r|^N$. In particular a negative first entry at odd $N$ is harmless. Take the maximum \emph{before} squaring.

The interpolation theorem and performance estimation problem (PEP) of Taylor, Hendrickx and Glineur \cite[Thms.~4--5]{THG} led to the conjecture and to both lower examples. Several closely related results have different initial or terminal data.

\emph{Even horizons.}
For $N=2k$, $k\ge1$, use the gap at the midpoint. First take $0<h<2$, $\kappa<1$ with $p\ne0$, $h\ne1$. In the notation of \eqref{eq:poly}, Kim \cite[Thms.~1.3 and 1.5]{Kim} and Rotaru, Glineur and Patrinos \cite[Thms.~2.2--2.3]{RGP} give
\[
 \frac{2(f(x_k)-f_*)}{L}\le \Gamma_{2k}\nn{x_0-x_*}^2,\qquad
 \frac{\nn{\nabla f(x_{2k})}^2}{L^2}
       \le \Gamma_{2k}\frac{2(f(x_k)-f_*)}{L}.
\]
Multiplication and a square root give $\Gamma_{2k}$. Singular steps follow by continuity for each fixed objective. Section~\ref{sec:lower} covers endpoints and equal curvature. For zero steps in a block use $2(f-f_*)/L\le\nn{x-x_*}^2$ or $\nn{\nabla f}^2/L^2\le2(f-f_*)/L$. Splitting $2k+1$ into $k$ and $k+1$ instead gives $\sqrt{\Gamma_{2k}\Gamma_{2k+2}}$. This is sharp if both factors use the oscillatory branch, since the quadratic then attains the product. For $0<h\le1$ and $\kappa<1$ it is strictly loose. Indeed all three factors use the first branch. With $N=2k+1$ and $a_j=1/P_j$, \eqref{eq:s} below gives $a_N^2-a_{N-1}a_{N+1}=h^2(1-\kappa)p^{-N-1}>0$.

\emph{The convex case.}
For $\kappa=0$, Wang et al.\ \cite[Thm.~3.1 and Rem.~3.1]{WMYZ} proved the corresponding proximal residual bound for $0<h\le\sqrt2$. It applies to the gradient since $f/L$ is the Moreau envelope of $((f/L)^*-\nn{\cdot}^2/2)^*$, where a superscript star denotes convex conjugation. Grimmer, Shu and Wang \cite[Ex.~2]{GSW} singled out the constant schedule compatible with $s$-composability. Zhao \cite{Zhao} and Chikhi \cite[Thm.~2]{Chikhi} proved its composability. Chikhi \cite[Thm.~3]{Chikhi} determined the unique optimal constant step and value, using the matching upper bound where $(h-1)^N(1+Nh)=1$ and lower bounds elsewhere. Subsequently Jones \cite{Jones} proved the entire convex curve, including equality cases and a proximal version, with a Lean formalization. His construction uses a family of quadratic roots on the oscillatory branch and a scaling argument on the other branch. Liu \cite[App.~A.1]{Liu} also obtains the first branch and its joint potential by rescaling Chikhi's inequality.

\emph{Positive lower curvature.}
The function-gap and gradient estimates above settle all even horizons. For $h\ge 2/(1+\kappa)$ the usual distance contraction alone suffices. The gradient result in Zhang and Jiang \cite[Thm.~3.3]{ZJ} uses an initial function gap. Appendix~\ref{sec:primitive} connects our certificate to their primitive schedules. The remaining issue in these comparisons is the odd-horizon curve with an initial distance bound. Our proof works uniformly in $N$ and $\kappa$. It extends the factorized interpolation weights of \cite[\S4]{Chikhi} to nonzero lower curvature. As in \cite[Prop.~2.1]{Kim}, one can relax a curvature constraint. The smaller-step side needs a correction of known sign. The larger-step side may require an auxiliary \emph{negative} lower curvature.

\subsection{Attaining examples and the switch}\label{sec:lower}
The cases $N=0$ or $h=0$ follow from $\nn{\nabla f(x_0)}\le LR$, with equality on $Lx^2/2$. If $R=0$ the sequence is stationary. For $N=0$ or $R=0$ all steps minimize the worst-case norm. When $\mu=L$ the two quadratic models of $f$ coincide, so $f(x)=f_*+L\nn{x-x_*}^2/2$. Its factor is $|r|^N$, as in \eqref{eq:poly}. For $h=2$, cocoercivity makes the distance nonincreasing and $Lx^2/2$ attains the factor one. In fact for $h>2$, comparison to a step of length $2/L$ and the triangle inequality give distance growth at most $1+(h-2)=h-1$ per step. The same quadratic is then sharp with factor $(h-1)^N$. We henceforth suppose $N\ge1$, $R>0$, $0<h<2$ and $\kappa<1$.

For $p>0$ put
\begin{equation}\label{eq:s}
 S_j(p)=\sum_{\ell=1}^j p^{-\ell},\qquad
 a_j(p,r)=1+(1+r)S_j(p).
\end{equation}
Then $P_N=1/a_N(p,r)$. From $x_0=R$ on the real line the two objectives are
\begin{equation}\label{eq:examples}
 f_{1,\tau}(x)=
 \begin{cases}
 Lx^2/2,& |x|\le\tau,\\
 \mu x^2/2+(L-\mu)(\tau|x|-\tau^2/2),& |x|\ge\tau,
 \end{cases}
 \qquad f_2(x)=Lx^2/2 .
\end{equation}
Both are in the class by their continuous piecewise linear derivatives. With $\tau=R/a_N$, the first trajectory satisfies
\[
 x_i=\tau a_{N-i},\qquad
 \nabla f_{1,\tau}(x_i)=L\tau p^{i-N}.
\]
Indeed $1+(1-p)S_j=p^{-j}$ and $p a_{j+1}=a_j+p+r$, so the formulas follow by substitution. In particular $x_N=\tau$. The second trajectory is $x_i=(-r)^iR$. For the lower bound in a Hilbert space use either example on a line and $L\nn{\cdot}^2/2$ on the orthogonal complement.

For $0<h\le1$, $P_N>|1-h|^N$ since $p>1-h$ and $a_N(1-h,r)=(1-h)^{-N}$ for $h<1$. On $[0,2/(1+\kappa)]$ the first branch $P_N$ decreases strictly since $S_N$ is positive and nondecreasing in $h$. From $h=1$ on, $(h-1)^N$ increases strictly. At the right endpoint, $p=r$ and $r^Na_N(r,r)>1$ for $0<\kappa<1$, by \eqref{eq:s}. The same strict inequality holds at $\kappa=0$, $r=1$. For $h\ge 2/(1+\kappa)$ the denominator in \eqref{eq:poly} is at least one and $|p|\le r$. Consequently the unique positive switch $h_*$ lies in $(1,2/(1+\kappa))$ and solves
\begin{equation}\label{eq:balance}
 (h_*-1)^N \bigl(1+h_* S_N(1-\kappa h_*)\bigr)=1.
\end{equation}
It is the unique minimizer even over all positive steps, since $f_2$ gives a factor at least one for $h\ge2$. For $N\ge1$, $R>0$ and $\kappa=1$ the minimizing step is $1$.

Write $H=2/(1+\kappa)$ and make the dependence of $P_N$ on $h$ explicit. By strict decrease on $[1,H]$,
\begin{equation}\label{eq:bracket}
 1+P_N(H)^{1/N}< h_* <
 \min\{H,\,1+P_N(1)^{1/N}\}.
\end{equation}
Here $0\le\kappa<1$. For $\kappa>0$ this gives
$P_N(H)^{-1}=(\kappa-1)/\kappa+\kappa^{-1}((1+\kappa)/(1-\kappa))^N$.
The lower step estimate printed after Conjecture~3 on p.~22 of the author manuscript \cite{THG} appears to omit the second factor $\kappa^{-1}$. Its base would be $-2/9$ at $N=2$, $\kappa=1/4$. This issue is separate from the conjectured rate.

\emph{Dependence on $N$ and $\kappa$.}
For fixed $\kappa<1$, the switch increases strictly with $N$. Indeed, at the $(N+1)$-step switch the prefix inequality of Lemma~\ref{lem:weights} below gives $r^N a_N>1$. For fixed $N$ the switch decreases strictly with $\kappa$, since $S_N(1-\kappa h)$ increases strictly where $p>0$ (compare at the switch for the larger $\kappa$). It tends to one as $\kappa\uparrow1$ by the bracket. For $0<\kappa<1$ write $c=(h_*-1)/(1-\kappa h_*)$. Balance gives
\[
 c^N=\frac{\kappa}{1-(1-\kappa)(1-\kappa h_*)^N},\qquad h_*=\frac{1+c}{1+\kappa c}.
\]
Thus $c\to1$ and $h_*\to H$ as $N\to\infty$. For $\kappa=0$, \eqref{eq:bracket} gives the same limit $H=2$ and the one-step switch is $\sqrt2$.

\section{Reduction to a history inequality}\label{sec:red}
Translate the minimizer to the origin and subtract the minimum value. In the proof, rescale the objective to $F=(h/L)(f-f_*)$, put $F_i=F(x_i)$, $g_i=\nabla F(x_i)$ and use unit steps $x_{i+1}=x_i-g_i$. The lower and upper curvatures are $m=1-p$ and $h=1+r$. Write $b=h-m=p+r>0$. We will also use these letters for relaxed curvature bounds on the \emph{same} data. In particular we allow $m<0$ in the auxiliary argument.

\subsection{Interpolation}
For $d=x_i-x_j$, $e=g_i-g_j$ define the directed slack
\begin{equation}\label{eq:q}
 Q_{ij}^{p,r}=2(F_i-F_j-\ip{g_j}{d})-m\nn{d}^2-\frac1b\nn{e-md}^2.
\end{equation}
It is nonnegative whenever $F$ satisfies the two first-order quadratic bounds with curvatures $m,h$. To see this even for $m<0$, subtract $m\nn{x}^2/2$ and the affine tangent of the resulting function at $x_j$. The resulting convex function has minimum zero and upper curvature $b$. Applying its upper model at $x_i$ with displacement $-(e-md)/b$ gives \eqref{eq:q}. For $0\le m<h$ these inequalities on all ordered pairs are also sufficient for interpolation \cite[Thm.~4]{THG}. Only necessity is used in the upper bound.

With $V_{ij}=hd-e$ and $U_{ij}=e-md$, expansion gives
\begin{align}
 Q_{ik} &= Q_{ij}+Q_{jk}+\frac{2}{b}\ip{V_{ij}}{U_{jk}},
 \label{eq:concat}\\
 Q_{ij}+Q_{ji}&=\frac{2}{b}\ip{V_{ij}}{U_{ij}}. \label{eq:pair}
\end{align}
Superscripts are suppressed when unambiguous. For $1\le j\le N$, let
\[
 V_j=V_{j-1,j}=r g_{j-1}+g_j,\qquad
 U_j=U_{j-1,j}=p g_{j-1}-g_j .
\]
The choice of unit steps makes these expressions independent of the absolute positions. In particular
\begin{equation}\label{eq:adj}
 Q_{j-1,j}=2(F_{j-1}-F_j)+(r-1)\nn{g_{j-1}}^2-b^{-1}\nn{V_j}^2 .
\end{equation}

\subsection{Separating the initial distance from the history}
For $p>0$ write $S_j=S_j(p)$, $a_j=a_j(p,r)$ and $w_i=p^{-i-1}$. Define
\begin{equation}\label{eq:history}
 \HH_N(p,r)=2b\sum_{i<N}w_i(F_i-F_N)-r\sum_{i<N}w_i\nn{g_i}^2
                 -S_N a_N\nn{g_N}^2 .
\end{equation}
Here and below $i<N$ in a sum means $0\le i<N$. The identity
\[
 h\bigl(p\nn{x_i}^2-\nn{x_{i+1}}^2\bigr)
 = bQ_{*i}+2bF_i-r\nn{g_i}^2
\]
follows from $x_*=g_*=0$ and $F_*=0$. Multiply by $w_i$ and sum. Whenever $\HH_N(p,r)\ge0$, this yields the stronger joint estimate
\begin{equation}\label{eq:joint}
 h\nn{x_0}^2\ge h p^{-N}\nn{x_N}^2+2b S_N F_N+S_N a_N\nn{g_N}^2 .
\end{equation}
Suppose the true objective is convex and $h$ is its actual upper bound. Then $h\nn{x_N}\ge\nn{g_N}$ and $2hF_N\ge\nn{g_N}^2$, the latter by the upper model with displacement $-g_N/h$. These facts hold even when the $p$ used in \eqref{eq:joint} corresponds to a \emph{relaxed} negative lower bound. Since $p^{-N}+bS_N=a_N$ and $1+hS_N=a_N$, we get
\begin{equation}\label{eq:finish}
 \nn{g_N}\le \frac{h}{a_N}\nn{x_0}.
\end{equation}

At convex balance ($p=1$, $a_N=r^{-N}$), dividing \eqref{eq:history} by $h$ recovers Chikhi's expression \cite[(5)]{Chikhi}. For $h>h_*$ the direct extension of $\HH_N(p,r)\ge0$ with the original $p>0$ is false. Indeed, for $F(x)=h\nn{x}^2/2$ and $x_0\ne0$ all $Q_{*i}$ and both terminal slacks vanish, and
\begin{equation}\label{eq:obstruction}
 \HH_N(p,r)=h\bigl(1-a_N^2r^{2N}\bigr)\nn{x_0}^2<0 .
\end{equation}
This identifies why the coefficient must change to the right of the switch.

\section{A positive certificate at balance}\label{sec:balance}
We now work with any parameters satisfying
\begin{equation}\label{eq:balanced}
 N\ge1,\qquad 0<r<1,\qquad r<p,\qquad
 a_N=t_N,\qquad t_j=r^{-j}.
\end{equation}
There is no restriction $p\le1$ here. Define $T_j=(t_j^2-1)/(1+r)$. The basic identities are
\begin{equation}\label{eq:rec}
 p S_{j+1}=1+S_j,\quad p a_{j+1}=a_j+b,\quad
 r t_{j+1}=t_j,\quad r^2 T_{j+1}=T_j+1-r .
\end{equation}

\begin{lemma}[Weights]\label{lem:weights}
Under \eqref{eq:balanced}, $a_j>t_j$ for $0<j<N$. Starting with $v_1=1$, set
\begin{equation}\label{eq:scale}
 v_{j+1}=v_j\frac{a_j-t_j}{a_j+t_j}\quad (1\le j<N),\qquad
 K=\frac b{2(1+r)} .
\end{equation}
For $1\le j\le N$ define
\begin{equation}\label{eq:weights}
 A_j=\frac{1+t_j}{v_j},\quad C_j=\frac{a_j-1}{v_j},\quad
 B_j=K v_j(a_j-1),\quad D_j=K v_j(t_j-1).
\end{equation}
Set $A_0=C_0=B_{N+1}=D_{N+1}=0$. Both $A,C$ increase strictly, and $B,D$ decrease strictly on their indicated ranges. All four are positive at $1,\ldots,N$. Moreover
\begin{align}
 A_j B_j-C_j D_j&=bS_j,& 2A_jD_j&=bT_j, \label{eq:products}\\
 p C_j-r A_j&=A_{j-1}+C_{j-1} &&(1\le j\le N), \label{eq:linkac}\\
 B_{j-1}-D_{j-1}&=p B_j+rD_j &&(2\le j\le N),\qquad B_N=D_N . \label{eq:linkbd}
\end{align}
\end{lemma}
\begin{proof}
The successive differences of $r^j a_j$ have signs given by
\[
 p(r^{j+1}a_{j+1}-r^j a_j)=r^j\bigl(rb-(p-r)a_j\bigr).
\]
The parenthesis decreases strictly. Since $r^j a_j$ starts and ends at one, it is strictly above one at all interior indices. Thus $v_j>0$ and decreases strictly, giving the assertions for $A,C$.

To check $B,D$, use $p>r$ to obtain
\[
 (1-r)S_j<t_j-1,\quad a_j-t_j<2rS_j,\quad
 w_j<t_{j+1}\qquad (1\le j<N).
\]
Summing $p^{-\ell}<r^{-\ell}$ gives the first inequality, which implies the second. Clearing the common factor $K v_j/(a_j+t_j)$ from the two successive differences gives, respectively,
\begin{align*}
 (a_j-1)(a_j+t_j)-(a_{j+1}-1)(a_j-t_j)
   &=(1+r)\bigl(2t_jS_j-w_j(a_j-t_j)\bigr)>0,\\
 (t_j-1)(a_j+t_j)-(t_{j+1}-1)(a_j-t_j)
   &=(1+r)t_{j+1}\bigl(t_j-1-(1-r)S_j\bigr)>0 .
\end{align*}
The products in \eqref{eq:products} are immediate. By \eqref{eq:rec},
$p C_j-r A_j=(a_{j-1}-t_{j-1})/v_j$, giving \eqref{eq:linkac} also for $j=1$. Similarly $pB_j+rD_j=K v_j(a_{j-1}+t_{j-1})$. This gives \eqref{eq:linkbd}, whose endpoint equality is precisely balance.
\end{proof}

\begin{lemma}[Exact history certificate]\label{lem:history}
For $x_{j+1}=x_j-g_j$ and parameters satisfying \eqref{eq:balanced},
\begin{equation}\label{eq:cert}
 \HH_N(p,r)=
 \sum_{0\le i<j\le N}\left[
 (A_{i+1}-A_i)(B_j-B_{j+1})Q_{ij}+
 (C_{i+1}-C_i)(D_j-D_{j+1})Q_{ji}\right].
\end{equation}
In particular, interpolation implies $\HH_N(p,r)\ge0$.
\end{lemma}
\begin{proof}
Set
\begin{align*}
 P_j^+ &=\sum_{i<j}(A_{i+1}-A_i)Q_{ij},&
 P_j^- &=\sum_{i<j}(C_{i+1}-C_i)Q_{ji},\\
 Z_j&=\sum_{\ell=1}^j A_\ell V_\ell,&
 W_j&=\sum_{\ell=1}^j C_\ell U_\ell .
\end{align*}
These four quantities are zero at $j=0$. Write $\Delta P_j=P_j-P_{j-1}$. Because the increments $V_\ell$ and $U_\ell$ sum to $V_{ij}$ and $U_{ij}$ over $i<\ell\le j$, \eqref{eq:concat} gives
\begin{align}
 \Delta P_j^+ &= A_j Q_{j-1,j}+\tfrac2b\ip{Z_{j-1}}{U_j},\nonumber\\
 \Delta P_j^- &= C_j Q_{j,j-1}+\tfrac2b\ip{W_{j-1}}{V_j}.
 \label{eq:cut}
\end{align}
For example, the coefficient of $V_\ell$ in $\sum_{i<j-1}(A_{i+1}-A_i)V_{i,j-1}$ is $A_\ell$. Also \eqref{eq:linkac} gives
\[
 W_j-Z_j=-(A_j+C_j)g_j
\]
by telescoping. Multiply the two lines of \eqref{eq:cut} by $B_j,D_j$ and add. Replace $Q_{j,j-1}$ by $2\ip{U_j}{V_j}/b-Q_{j-1,j}$. The result is $bS_jQ_{j-1,j}+2M_j/b$, where
\[
 M_j=B_j\ip{Z_{j-1}}{U_j}+D_j\ip{W_j}{V_j}.
\]
Substitute $W_j=Z_{j-1}+r A_jg_{j-1}-C_j g_j$ and put $Y_j=(B_j-D_j)\ip{Z_j}{g_j}$ for $j\ge1$, $Y_0=0$. Since
$B_j U_j+D_j V_j=(pB_j+rD_j)g_{j-1}-(B_j-D_j)g_j$,
\eqref{eq:linkbd} and $Z_0=0$ give
\begin{align*}
 M_j+Y_j-Y_{j-1}
 &=A_jD_j\ip{r g_{j-1}-g_j}{V_j}
       +(A_jB_j-C_jD_j)\ip{g_j}{V_j}\\
 &=\tfrac b2 T_j\bigl(r^2\nn{g_{j-1}}^2-\nn{g_j}^2\bigr)
       +b S_j\ip{g_j}{V_j}.
\end{align*}
Inserting \eqref{eq:adj} now cancels every mixed product. Explicitly,
\begin{align*}
 &B_j\Delta P_j^++D_j\Delta P_j^-+\tfrac2b(Y_j-Y_{j-1})\\
 &=2bS_j(F_{j-1}-F_j)
 +\bigl([b(r-1)-r^2]S_j+r^2T_j\bigr)\nn{g_{j-1}}^2
 +(S_j-T_j)\nn{g_j}^2 .
\end{align*}
The coefficient in parentheses is $-r w_{j-1}-(S_{j-1}-T_{j-1})$ by \eqref{eq:rec}. Sum over $j=1,\ldots,N$. On the left $Y_N=0$ and summation by parts gives the right side of \eqref{eq:cert}. On the right, $\sum_{j=1}^N S_j(F_{j-1}-F_j)=\sum_{i<N}w_i(F_i-F_N)$, and balance gives $S_N-T_N=-S_Na_N$. This proves the identity.
\end{proof}

\section{Reaching the full curve}\label{sec:transfer}
We return to the true parameters $p=1-\kappa h$, $r=h-1$ with $0<h<2$, $0\le\kappa<1$. We keep the unit step and relax one curvature bound at a time.

\subsection{Up to the switch}
If $h\le h_*$ then $p>0$ and $r<p$. There exists $\hr\in(0,p)$ with $\hr\ge r$ such that
\[
 \hr^N a_N(p,\hr)=1 .
\]
Indeed the left side increases strictly as a function of $\hr\ge0$. At $\max(0,r)$ it is at most one, and at $p$ it is greater than one since $p^N a_N(p,p)=1+2p^{N+1}S_N(p)$. Thus Lemma~\ref{lem:history} applies with upper curvature $1+\hr$ and unchanged lower curvature. It gives $\HH_N(p,\hr)\ge0$.

To recover the original $r$, subtract the two history expressions and use $1+(1-p)S_N=p^{-N}$. One obtains the exact identity
\begin{align}
 (p+\hr)\HH_N(p,r)
 &= (p+r)\HH_N(p,\hr) +(\hr-r)\mathcal L_N,\label{eq:move}\\
 \mathcal L_N
 &=p\sum_{i<N}w_i\nn{g_i}^2-p^{-N} S_N\nn{g_N}^2\nonumber\\
 &=\sum_{j=1}^N p^{-j}S_j\bigl(p^2\nn{g_{j-1}}^2-\nn{g_j}^2\bigr).
 \label{eq:loss}
\end{align}
The last equality follows from $pS_j=1+S_{j-1}$. Every summand is nonnegative by the \emph{original} interpolation inequalities. Indeed, \eqref{eq:pair} gives
\begin{equation}\label{eq:contraction}
 p^2\nn{g_{j-1}}^2-\nn{g_j}^2
 =p\bigl(Q_{j-1,j}+Q_{j,j-1}\bigr)
   +\frac{p-r}{p+r}\nn{U_j}^2 .
\end{equation}
Consequently $\HH_N(p,r)\ge0$. Applying \eqref{eq:finish} and undoing the scaling gives the first branch.

\subsection{From the switch onward}
If $h\ge h_*$ then $0<r<1$. Select $\hp>r$ with
\[
             r^N a_N(\hp,r)=1 .
\]
There is a unique solution since the left side is strictly decreasing in $\hp>0$, is greater than one at $r$, and tends to $r^N<1$. Also $\hp\ge p$. This is immediate for $p\le r$, and follows from $r^Na_N(p,r)\ge1$ otherwise. The original data still satisfy \eqref{eq:q} with lower bound $1-\hp$ and unchanged upper bound $h$. Lemma~\ref{lem:history} gives $\HH_N(\hp,r)\ge0$. Now \eqref{eq:finish} gives the factor $1/a_N(\hp,r)=r^N$. This argument also covers $p=0$ and $p<0$ without taking inverse powers of $p$. It completes the proof of Theorem~\ref{thm:main}.

\begin{corollary}[A joint terminal bound]\label{cor:joint}
For $0<h<2$, $\kappa<1$ and $N\ge1$, put $q=p$ on the first branch and $q=\hp$ on the second. With $S=S_N(q)$ and $a=1+hS=1/\Gamma_N$,
\begin{equation}\label{eq:strong}
 q^{-N}\nn{x_N-x_*}^2+\frac{2(q+r)S}{L}(f(x_N)-f_*)
       +\frac{hSa}{L^2}\nn{\nabla f(x_N)}^2\le \nn{x_0-x_*}^2 .
\end{equation}
\end{corollary}
\begin{proof}
This is \eqref{eq:joint} in the original units. At $\kappa=0$ on the first branch this is the potential of Jones \cite{Jones}, and at convex balance it is \cite[Thm.~2]{Chikhi}.
\end{proof}

\section{All attaining trajectories}\label{sec:eq}
\begin{proposition}\label{prop:rigidity}
Suppose $N\ge1$, $0<h<2$, $\kappa<1$ and $R>0$. Work in the unit-step coordinates of Section~\ref{sec:red}. Every maximizing trajectory has $\nn{x_0}=R$, $x_N=g_N/h$, and
\begin{equation}\label{eq:rigid}
 g_i=p^i u+(-r)^i v\qquad(0\le i\le N),\qquad u\perp v .
\end{equation}
Below $h_*$ one has $v=0$, and above $h_*$ one has $u=0$. At $h_*$ all orthogonal mixtures with the stated initial radius occur. This describes the sampled trajectory. The values $F_i$ are fixed by $2hF_N=\nn{g_N}^2$ and $Q_{iN}=0$, and Appendix~\ref{sec:extensions} determines where the run fixes the objective.
\end{proposition}
\begin{proof}
Equality forces saturation of the radius constraint and both terminal estimates in \eqref{eq:joint}, since their coefficients are strictly positive. In particular $x_N=g_N/h$. For example, cocoercivity gives $\ip{x_N}{g_N}\ge\nn{g_N}^2/h$, so equality of the norms forces equality of the vectors.

All coefficients in \eqref{eq:cert} are strictly positive. The history inequality used at the auxiliary parameters must be tight, by \eqref{eq:joint} and, on the first branch, \eqref{eq:move}. Hence every directed slack among the iterates vanishes at those parameters. The two identities
\begin{align}
 Q_{ij}^{p,\hr}-Q_{ij}^{p,r}
 &=\frac{\hr-r}{(p+r)(p+\hr)}\nn{U_{ij}}^2,\label{eq:uppergap}\\
 Q_{ij}^{\hp,r}-Q_{ij}^{p,r}
 &=\frac{\hp-p}{(p+r)(\hp+r)}\nn{V_{ij}}^2\label{eq:lowergap}
\end{align}
follow by expansion. Below the switch $\hr>r$, so every $U_j$ is zero. Above it $\hp>p$, so every $V_j$ is zero. In both cases the original slacks also vanish. This proves the claimed recurrences away from balance.

At balance, put $Z_i=h x_i-g_i$ and $W_i=g_i-mx_i$. Since all slacks vanish, \eqref{eq:concat} gives
$\ip{Z_i-Z_j}{W_j-W_k}=0$ for every $i,j,k$. Fixing $j=0$ shows that the spans of all $V_j$ and all $U_j$ are orthogonal. The identity $b g_{j-1}=V_j+U_j$ puts $g_{j-1}$ in their sum, as does $g_j=V_j-rg_{j-1}$. Since $U_j=pg_{j-1}-g_j$ and $V_j=rg_{j-1}+g_j$, the first component is multiplied by $p$ and the second by $-r$ at each step. This proves \eqref{eq:rigid}.

Finally $x_i=g_N/h+\sum_{j=i}^{N-1}g_j$ fixes the positions. At balance the first component of $x_0$ is $p^Na_Nu/h$ and the second is $v/h$. On the corresponding orthogonal lines take the sum of the two objectives in \eqref{eq:examples}, using the first component's initial length divided by $a_N$ as its breakpoint. Omit a zero component. This realizes every such mixture and shows that two dimensions can be necessary to describe an extremal trajectory. Appendix~\ref{sec:stable} quantifies this description.
\end{proof}

\section{A one-dimensional comparison up to the switch}\label{sec:region}
We can reproduce two terminal quantities simultaneously. This statement applies to arbitrary runs, including those that do not attain the worst case.

\begin{theorem}[Attainable pairs]\label{thm:pairs}
Let $0\le\kappa<1$, $N\ge1$ and $0<h\le h_*$. Put
\[
 a=a_N(p,r),\qquad \beta=\frac{\kappa}{1-\kappa},\qquad
 s=\frac{\nn{\nabla f(x_N)}}{L},\qquad \phi=\frac{f(x_N)-f_*}{L}.
\]
The possible pairs $(s,\phi)$ for initial distance at most $R$ are exactly
\begin{equation}\label{eq:region}
 s\ge0,\qquad
 \exists z\ge0:\quad z+as\le R,\quad \beta z\le s,\quad
 2\phi=s^2+2sz-\beta z^2.
\end{equation}
Every pair occurs on $f_{1,\tau}$ in \eqref{eq:examples}, with $\tau=s-\beta z$ and $x_0=z+as$.
\end{theorem}
\begin{proof}
Let $e=\nabla f(x_N)/L$, $y=x_N-x_*-e$, $D=\nn{y}$ and $B=2\phi-s^2$. Interpolation with the minimizer in both orders, now for $f/L$, gives
\begin{equation}\label{eq:ends}
 \beta D^2\le B\le 2\ip{e}{y}-\beta D^2 \le 2sD-\beta D^2.
\end{equation}
In particular $\beta D\le s$. Put $A=p^{-N}$. Then $A+(p+r)S_N=a$ and $A(1+\beta)=1+\beta a$. Substitute $x_N-x_*=y+e$ into \eqref{eq:strong}. Using $2\ip{e}{y}\ge B+\beta D^2$ gives
\begin{equation}\label{eq:budget}
 R^2\ge A D^2+2A\ip{e}{y}+(a-A)B+a^2s^2
      \ge (1+\beta a)D^2+aB+a^2s^2 .
\end{equation}
By \eqref{eq:ends} there is $z\in[0,D]$ with $B=2sz-\beta z^2$. Replacing $D$ by $z$ on the right of \eqref{eq:budget} gives $(z+as)^2\le R^2$.

Conversely $\tau=s-\beta z$ belongs to $[0,s]$. On the stated objective, the iterates satisfy $x_i=z+s a_{N-i}$ and $\nabla f(x_i)=Ls p^{i-N}$ by substitution in the outer formula of \eqref{eq:examples}. They stay at or above $\tau$. At $x_N=z+s$ we have $2f(x_N)/L=(z+s)^2-(1-\kappa)(z+s-\tau)^2=s^2+2sz-\beta z^2$. Thus \eqref{eq:region} is sufficient.
\end{proof}

Taking $z=0$ and $s=R/a$ recovers the first branch of Theorem~\ref{thm:main}. For fixed $z$, the largest gap uses $s=(R-z)/a$. Maximizing that quadratic in $z$ gives $z=(a-1)R/(2a-1+\beta a^2)$ and $2\phi_{\max}=R^2/a_{2N}$, consistent with \cite{Kim}. The same comparison applied with $R=\nn{x_0-x_*}$ never increases the initial distance.

\medskip
\noindent\begin{minipage}{0.485\linewidth}\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\footnotesize,line join=round,
    every node/.style={inner sep=1.3pt},>=stealth]
\definecolor{osc}{HTML}{A44820}
\fill[accent!14] (27.000,12.000) -- (28.283,12.002) -- (29.567,12.009) -- (30.850,12.019) -- (32.133,12.034) -- (33.417,12.054) -- (34.700,12.077) --
(35.983,12.105) -- (37.267,12.137) -- (38.550,12.173) -- (39.833,12.214) -- (41.117,12.259) -- (42.400,12.308) -- (43.683,12.362) --
(44.967,12.420) -- (46.250,12.482) -- (47.533,12.548) -- (48.817,12.619) -- (50.100,12.694) -- (51.383,12.773) -- (52.667,12.857) --
(53.950,12.944) -- (55.233,13.037) -- (56.517,13.133) -- (57.800,13.234) -- (59.083,13.338) -- (60.367,13.448) -- (61.650,13.561) --
(62.933,13.679) -- (64.217,13.801) -- (65.500,13.927) -- (66.783,14.058) -- (68.067,14.193) -- (69.350,14.332) -- (70.633,14.476) --
(71.917,14.623) -- (73.200,14.776) -- (74.483,14.932) -- (75.767,15.092) -- (77.050,15.257) -- (78.333,15.427) -- (79.617,15.600) --
(80.900,15.778) -- (82.183,15.960) -- (83.467,16.146) -- (84.750,16.337) -- (86.033,16.532) -- (87.317,16.731) -- (88.600,16.934) --
(89.883,17.142) -- (91.167,17.354) -- (92.450,17.570) -- (93.733,17.791) -- (95.017,18.016) -- (96.300,18.245) -- (97.583,18.478) --
(98.867,18.716) -- (100.150,18.958) -- (101.433,19.204) -- (102.717,19.455) -- (104.000,19.710) -- (105.283,19.969) -- (106.567,20.232) --
(107.850,20.500) -- (109.133,20.772) -- (110.417,21.048) -- (111.700,21.329) -- (112.983,21.614) -- (114.267,21.903) -- (115.550,22.196) --
(116.833,22.494) -- (118.117,22.796) -- (119.400,23.102) -- (120.683,23.413) -- (121.967,23.727) -- (123.250,24.046) -- (124.533,24.370) --
(125.817,24.698) -- (127.100,25.029) -- (128.383,25.366) -- (129.667,25.706) -- (130.950,26.051) -- (132.233,26.400) -- (133.517,26.753) --
(134.800,27.111) -- (136.083,27.473) -- (137.367,27.839) -- (138.650,28.210) -- (139.933,28.585) -- (141.217,28.964) -- (142.500,29.347) --
(143.783,29.735) -- (145.067,30.126) -- (146.350,30.523) -- (146.778,30.656) -- (147.633,30.923) -- (148.917,31.328) -- (150.200,31.737) --
(151.483,32.150) -- (152.767,32.568) -- (154.050,32.990) -- (155.220,33.378) -- (155.333,33.416) -- (156.617,33.846) -- (157.900,34.281) --
(159.183,34.720) -- (160.467,35.164) -- (161.750,35.611) -- (163.033,36.063) -- (164.317,36.519) -- (165.600,36.980) -- (166.883,37.444) --
(168.167,37.913) -- (169.450,38.387) -- (170.733,38.864) -- (172.017,39.346) -- (173.300,39.832) -- (174.583,40.323) -- (175.867,40.817) --
(177.150,41.316) -- (178.433,41.820) -- (179.717,42.327) -- (181.000,42.839) -- (181.000,42.839) -- (179.717,47.600) -- (178.433,52.119) --
(177.150,56.394) -- (175.867,60.426) -- (174.583,64.215) -- (173.300,67.761) -- (172.017,71.064) -- (170.733,74.123) -- (169.450,76.940) --
(168.167,79.514) -- (166.883,81.844) -- (165.600,83.932) -- (164.317,85.776) -- (163.033,87.378) -- (161.750,88.736) -- (160.467,89.851) --
(159.183,90.724) -- (157.900,91.353) -- (156.617,91.739) -- (155.333,91.882) -- (155.220,91.883) -- (154.050,91.781) -- (152.767,91.438) --
(151.483,90.852) -- (150.200,90.023) -- (148.917,88.950) -- (147.633,87.635) -- (146.778,86.623) -- (146.350,86.091) -- (145.067,84.506) --
(143.783,82.938) -- (142.500,81.388) -- (141.217,79.854) -- (139.933,78.338) -- (138.650,76.839) -- (137.367,75.357) -- (136.083,73.892) --
(134.800,72.444) -- (133.517,71.014) -- (132.233,69.600) -- (130.950,68.204) -- (129.667,66.825) -- (128.383,65.463) -- (127.100,64.118) --
(125.817,62.790) -- (124.533,61.479) -- (123.250,60.186) -- (121.967,58.910) -- (120.683,57.650) -- (119.400,56.408) -- (118.117,55.183) --
(116.833,53.975) -- (115.550,52.785) -- (114.267,51.611) -- (112.983,50.455) -- (111.700,49.315) -- (110.417,48.193) -- (109.133,47.088) --
(107.850,46.000) -- (106.567,44.929) -- (105.283,43.876) -- (104.000,42.839) -- (102.717,41.820) -- (101.433,40.817) -- (100.150,39.832) --
(98.867,38.864) -- (97.583,37.913) -- (96.300,36.980) -- (95.017,36.063) -- (93.733,35.164) -- (92.450,34.281) -- (91.167,33.416) --
(89.883,32.568) -- (88.600,31.737) -- (87.317,30.923) -- (86.033,30.126) -- (84.750,29.347) -- (83.467,28.585) -- (82.183,27.839) --
(80.900,27.111) -- (79.617,26.400) -- (78.333,25.706) -- (77.050,25.029) -- (75.767,24.370) -- (74.483,23.727) -- (73.200,23.102) --
(71.917,22.494) -- (70.633,21.903) -- (69.350,21.329) -- (68.067,20.772) -- (66.783,20.232) -- (65.500,19.710) -- (64.217,19.204) --
(62.933,18.716) -- (61.650,18.245) -- (60.367,17.791) -- (59.083,17.354) -- (57.800,16.934) -- (56.517,16.532) -- (55.233,16.146) --
(53.950,15.778) -- (52.667,15.427) -- (51.383,15.092) -- (50.100,14.776) -- (48.817,14.476) -- (47.533,14.193) -- (46.250,13.927) --
(44.967,13.679) -- (43.683,13.448) -- (42.400,13.234) -- (41.117,13.037) -- (39.833,12.857) -- (38.550,12.694) -- (37.267,12.548) --
(35.983,12.420) -- (34.700,12.308) -- (33.417,12.214) -- (32.133,12.137) -- (30.850,12.077) -- (29.567,12.034) -- (28.283,12.009) --
(27.000,12.000) -- cycle;
\draw[ink!21] (27.000,46.000) -- (181.000,46.000);
\node[left=1pt] at (27.000,46.000) {$0.01$};
\draw[ink!21] (27.000,80.000) -- (181.000,80.000);
\node[left=1pt] at (27.000,80.000) {$0.02$};
\node[below=1pt] at (27.000,12.000) {$0$};
\node[below=1pt] at (107.850,12.000) {$0.05$};
\node[below=1pt] at (181.000,12.000) {$2/21$};
\draw[ink!55,->] (27,12) -- (27,105) node[left] {$2\phi$};
\draw[ink!55,->] (27,12) -- (190,12) node[right] {$s$};
\draw[accent,line width=1.12pt] (27.000,12.000) -- (28.283,12.009) -- (29.567,12.034) -- (30.850,12.077) -- (32.133,12.137) -- (33.417,12.214) -- (34.700,12.308) --
(35.983,12.420) -- (37.267,12.548) -- (38.550,12.694) -- (39.833,12.857) -- (41.117,13.037) -- (42.400,13.234) -- (43.683,13.448) --
(44.967,13.679) -- (46.250,13.927) -- (47.533,14.193) -- (48.817,14.476) -- (50.100,14.776) -- (51.383,15.092) -- (52.667,15.427) --
(53.950,15.778) -- (55.233,16.146) -- (56.517,16.532) -- (57.800,16.934) -- (59.083,17.354) -- (60.367,17.791) -- (61.650,18.245) --
(62.933,18.716) -- (64.217,19.204) -- (65.500,19.710) -- (66.783,20.232) -- (68.067,20.772) -- (69.350,21.329) -- (70.633,21.903) --
(71.917,22.494) -- (73.200,23.102) -- (74.483,23.727) -- (75.767,24.370) -- (77.050,25.029) -- (78.333,25.706) -- (79.617,26.400) --
(80.900,27.111) -- (82.183,27.839) -- (83.467,28.585) -- (84.750,29.347) -- (86.033,30.126) -- (87.317,30.923) -- (88.600,31.737) --
(89.883,32.568) -- (91.167,33.416) -- (92.450,34.281) -- (93.733,35.164) -- (95.017,36.063) -- (96.300,36.980) -- (97.583,37.913) --
(98.867,38.864) -- (100.150,39.832) -- (101.433,40.817) -- (102.717,41.820) -- (104.000,42.839) -- (105.283,43.876) -- (106.567,44.929) --
(107.850,46.000) -- (109.133,47.088) -- (110.417,48.193) -- (111.700,49.315) -- (112.983,50.455) -- (114.267,51.611) -- (115.550,52.785) --
(116.833,53.975) -- (118.117,55.183) -- (119.400,56.408) -- (120.683,57.650) -- (121.967,58.910) -- (123.250,60.186) -- (124.533,61.479) --
(125.817,62.790) -- (127.100,64.118) -- (128.383,65.463) -- (129.667,66.825) -- (130.950,68.204) -- (132.233,69.600) -- (133.517,71.014) --
(134.800,72.444) -- (136.083,73.892) -- (137.367,75.357) -- (138.650,76.839) -- (139.933,78.338) -- (141.217,79.854) -- (142.500,81.388) --
(143.783,82.938) -- (145.067,84.506) -- (146.350,86.091) -- (146.778,86.623) -- (147.633,87.635) -- (148.917,88.950) -- (150.200,90.023) --
(151.483,90.852) -- (152.767,91.438) -- (154.050,91.781) -- (155.220,91.883) -- (155.333,91.882) -- (156.617,91.739) -- (157.900,91.353) --
(159.183,90.724) -- (160.467,89.851) -- (161.750,88.736) -- (163.033,87.378) -- (164.317,85.776) -- (165.600,83.932) -- (166.883,81.844) --
(168.167,79.514) -- (169.450,76.940) -- (170.733,74.123) -- (172.017,71.064) -- (173.300,67.761) -- (174.583,64.215) -- (175.867,60.426) --
(177.150,56.394) -- (178.433,52.119) -- (179.717,47.600) -- (181.000,42.839);
\draw[accent!75,line width=.9pt] (27.000,12.000) -- (28.283,12.002) -- (29.567,12.009) -- (30.850,12.019) -- (32.133,12.034) -- (33.417,12.054) -- (34.700,12.077) --
(35.983,12.105) -- (37.267,12.137) -- (38.550,12.173) -- (39.833,12.214) -- (41.117,12.259) -- (42.400,12.308) -- (43.683,12.362) --
(44.967,12.420) -- (46.250,12.482) -- (47.533,12.548) -- (48.817,12.619) -- (50.100,12.694) -- (51.383,12.773) -- (52.667,12.857) --
(53.950,12.944) -- (55.233,13.037) -- (56.517,13.133) -- (57.800,13.234) -- (59.083,13.338) -- (60.367,13.448) -- (61.650,13.561) --
(62.933,13.679) -- (64.217,13.801) -- (65.500,13.927) -- (66.783,14.058) -- (68.067,14.193) -- (69.350,14.332) -- (70.633,14.476) --
(71.917,14.623) -- (73.200,14.776) -- (74.483,14.932) -- (75.767,15.092) -- (77.050,15.257) -- (78.333,15.427) -- (79.617,15.600) --
(80.900,15.778) -- (82.183,15.960) -- (83.467,16.146) -- (84.750,16.337) -- (86.033,16.532) -- (87.317,16.731) -- (88.600,16.934) --
(89.883,17.142) -- (91.167,17.354) -- (92.450,17.570) -- (93.733,17.791) -- (95.017,18.016) -- (96.300,18.245) -- (97.583,18.478) --
(98.867,18.716) -- (100.150,18.958) -- (101.433,19.204) -- (102.717,19.455) -- (104.000,19.710) -- (105.283,19.969) -- (106.567,20.232) --
(107.850,20.500) -- (109.133,20.772) -- (110.417,21.048) -- (111.700,21.329) -- (112.983,21.614) -- (114.267,21.903) -- (115.550,22.196) --
(116.833,22.494) -- (118.117,22.796) -- (119.400,23.102) -- (120.683,23.413) -- (121.967,23.727) -- (123.250,24.046) -- (124.533,24.370) --
(125.817,24.698) -- (127.100,25.029) -- (128.383,25.366) -- (129.667,25.706) -- (130.950,26.051) -- (132.233,26.400) -- (133.517,26.753) --
(134.800,27.111) -- (136.083,27.473) -- (137.367,27.839) -- (138.650,28.210) -- (139.933,28.585) -- (141.217,28.964) -- (142.500,29.347) --
(143.783,29.735) -- (145.067,30.126) -- (146.350,30.523) -- (146.778,30.656) -- (147.633,30.923) -- (148.917,31.328) -- (150.200,31.737) --
(151.483,32.150) -- (152.767,32.568) -- (154.050,32.990) -- (155.220,33.378) -- (155.333,33.416) -- (156.617,33.846) -- (157.900,34.281) --
(159.183,34.720) -- (160.467,35.164) -- (161.750,35.611) -- (163.033,36.063) -- (164.317,36.519) -- (165.600,36.980) -- (166.883,37.444) --
(168.167,37.913) -- (169.450,38.387) -- (170.733,38.864) -- (172.017,39.346) -- (173.300,39.832) -- (174.583,40.323) -- (175.867,40.817) --
(177.150,41.316) -- (178.433,41.820) -- (179.717,42.327) -- (181.000,42.839);
\draw[ink!30,densely dotted] (181.000,12.000) -- (181.000,42.839);
\fill[ink] (155.220,91.883) circle (2pt) node[above=1pt] {$F$};
\fill[osc] (181.000,42.839) circle (2pt) node[right=2pt] {$G$};
\end{tikzpicture}

\end{minipage}\hfill
\begin{minipage}{0.495\linewidth}
\small\raggedright\textbf{Figure 2.} Attainable pairs for $N=3$, $h=4/3$, $\kappa=1/4$ and $R=1$. Here $a=21/2$. The marked runs start at $1$ with different breakpoints.
\smallskip\par\centering
\begin{tabular}{@{}lccc@{}}\toprule
Maximum & $s$ & $2\phi$ & $\tau$\\\midrule
Gap $F$ & $18/227$ & $16/681$ & $16/681$\\
Gradient $G$ & $2/21$ & $4/441$ & $2/21$\\\bottomrule
\end{tabular}
\end{minipage}

\subsection{Relaxed proximal point}\label{sec:proximal}
Let $\psi$ be proper, closed and $\delta$-strongly convex with a minimizer $x_*$, $\delta\ge0$. For $\lambda>0$ put
\[
 w_i=\operatorname{prox}_{\lambda\psi}(x_i),\qquad
 e_i=x_i-w_i,\qquad x_{i+1}=x_i-he_i,\qquad
 \beta=\lambda\delta,\quad\kappa=\beta/(1+\beta).
\]
The final residual $e_N$ uses one additional proximal evaluation after $N$ updates.
\begin{corollary}\label{cor:prox}
Given $\nn{x_0-x_*}\le R$ and $0\le h\le2$, the exact worst-case residual norm is $R\Gamma_N$ using this $\kappa$. Under the hypotheses of Theorem~\ref{thm:pairs} the attainable pairs $(s,\Delta)=(\nn{e_N},\lambda(\psi(w_N)-\psi(x_*)))$ satisfy exactly \eqref{eq:region} with $\phi=\Delta+s^2/2$. For $N\ge1$ and $0<h\le h_*$,
\[
 \max\Delta=\frac{R^2}{2a(2+\beta a)} .
\]
\end{corollary}
\begin{proof}
The proximal subproblem has a unique minimizer by closedness, coercivity and strict convexity. Use $f(x)=\min_w\{\lambda\psi(w)+\nn{x-w}^2/2\}$. At $y$ write $w=\operatorname{prox}_{\lambda\psi}(y)$ and $e=y-w$. Using $w$ at $x$ gives the upper model of curvature one. For the lower model minimize over $u$
\[
 \lambda\psi(w)+\ip{e}{u-w}+\tfrac\beta2\nn{u-w}^2+\tfrac12\nn{x-u}^2.
\]
This is a lower bound by proximal optimality and strong convexity. Completing the square gives $f(y)+\ip{e}{x-y}+\kappa\nn{x-y}^2/2$. Thus $\nabla f(y)=e$ and $f\in\FF_{\kappa,1}$ (the two models imply Lipschitz continuity of the gradient by \eqref{eq:pair} with lower bound zero). Its minimum is $\lambda\psi(x_*)$.

For sharpness, $\lambda\psi(u)=\beta u^2/2+\tau|u|$ gives $f_{1,\tau}$ with $L=1$ and $\mu=\kappa$, by soft thresholding. The indicator of $\{0\}$ gives $f_2$. Apply Theorems~\ref{thm:main} and~\ref{thm:pairs}. Finally $\Delta=sz-\beta z^2/2\le (R-z)z/a-\beta z^2/2$ with equality at the optimum for $z=R/(2+\beta a)$ and $s=(R-z)/a$. At $\delta=0$ this recovers the residual and gap bounds of \cite{Jones} and, for the optimal step, the residual result of \cite{Chikhi}.
\end{proof}

\section{Verification and reproducibility}\label{sec:check}
\paragraph{Scope of verification.}
Numerical tests serve as diagnostics. The project kernel replay checks the listed Lean theorems. A separate audit translates the upper bound and attainment to a common target, and a second Lean development proves that target independently of the original proof code. These checks do not cover every analytic argument in the appendices. File paths below refer to the separate research materials, which are outside the deposited source.

\paragraph{Performance estimation.}
At $L=R=1$ we maximize $\nn{\nabla f(x_N)}^2$ over $N+1$ values and the positive semidefinite Gram matrix of $x_0,\nabla f(x_0),\ldots,\nabla f(x_N)$. Impose $\nn{x_0}^2\le1$ and all ordered interpolation inequalities, including the minimizer, with iterates given by gradient descent \cite[Thms.~4--5]{THG}. In \code{src/pep.py} we tested the original and scaled formulations on $N=1,2,3$, $\kappa=0,1/4$ and $h=6/5,3/2,8/5$. On the larger grid the greatest apparent relative excess in squared norm was $1.024\cdot10^{-7}$. We reran the five largest apparent violations. Exact checks in the original units found negative interpolation slacks in all five (\code{src/audit_replay.py}).

A restricted dual used all edges except $i\to *$ for $i<N$, with one square $\nn{x_N-\nabla f(x_N)}^2$. At $(N,h,\kappa)=(1,4/3,1/4),(2,3/2,0),(2,4/3,3/8)$ the coefficient equations have unique solutions. The exact reconstructions agree with the general certificate.

For an odd horizon away from balance, take $N=3$ and $\kappa=1/4$. Direct iteration gives $(P_N,|r|^N)=(343/2971,1/125)$ at $h=6/5$ and $(125/1673,1/8)$ at $h=3/2$. The certificates verify both optima using the original interpolation constraints.

\begin{proposition}[Rational dual certificates]\label{prop:rational}
If $0<h<2$ and $0\le\kappa<1$ are rational and $N\ge1$, a sharp PEP dual exists with rational multipliers and a rational positive semidefinite slack matrix.
\end{proposition}
\begin{proof}
Use unit-step coordinates with $L=1$. The proof expresses $h\nn{x_0}^2-(h\Gamma_N^2)^{-1}\nn{g_N}^2$ as a nonnegative combination of actual interpolation slacks and squared norms. Indeed, use \eqref{eq:uppergap}--\eqref{eq:lowergap} for each auxiliary slack and \eqref{eq:contraction} on the left. For the terminal estimates use
\begin{align*}
 2h F_N-\nn{g_N}^2
 &=h Q_{N*}+\frac{m}{b}\nn{h x_N-g_N}^2,\\
 h^2\nn{x_N}^2-\nn{g_N}^2
 &=h(Q_{N*}+Q_{*N})+\left(1+\frac{2m}{b}\right)\nn{h x_N-g_N}^2 .
\end{align*}
At balance all coefficients are rational. Otherwise the positive square terms include the terminal discrepancy and all $U_j$ or all $V_j$, by strict relaxation and Lemma~\ref{lem:weights}. Their simultaneous vanishing leaves at most a line in the scalar variables $(x_0,g_0,\ldots,g_N)$. The attaining example supplies a nonzero rational vector on that line, so the slack matrix has exactly this kernel.

Fix the zero multipliers and impose cancellation of the function values and annihilation of this rational vector by the slack matrix. These are rational affine equations in the remaining weights, since $\Gamma_N$ is rational. Their rational solutions are dense in their real solution set by elimination. Strict positivity of the remaining weights and positive definiteness on the complementary space persist under sufficiently small perturbations. This gives a rational certificate.
\end{proof}

\paragraph{Rational replay.}
Run \code{python src/grid.py} with assertions enabled to check all 678 rows (677 distinct triples) using the parameter columns and stored rational duals. It rebuilds the scalar example, slacks and dual matrix from the original inequalities. After clearing denominators, it tests the exact null vector and uses integer elimination to prove positivity on a complement, or checks a rank-one factorization. This also covers the five apparent violations. A shorter test, \code{python src/rational_check.py}, includes those five and four pairs of rational points bracketing switches within $2^{-64}$.

\paragraph{Algebraic replay.}
Run \code{python src/replay.py} to check 33 explicit certificates, including irrational switches. Each file specifies example data, nonnegative interpolation weights and a sum of squared linear forms. The checker expands the slacks, tests feasibility and complementarity, and matches every function-value and Gram coefficient. Example gradients $e_i$ are raw, while the square vectors act on $g_i=h e_i$. The Lean slack $I$ equals $bQ$ in the unit-step notation. A polynomial modulus and a sign-changing rational interval specify each algebraic root. Rational interval refinement proves the signs.

\paragraph{Formal proof.}
In \code{lean}, run \code{lake build} then \texttt{lake env lean -{}-run KernelReplay.lean}. Lean~4 verifies the bound and attainment, including the endpoints, in \code{THG.sharp_space}. For $N>0$, \code{THG.conjecture_three} uses the original fraction and \code{THG.textbook} states the result using only mathlib definitions, including \code{StrongConvexOn} and \code{gradient}. Lean also checks the minimizing step, the necessary gradient modes, the mixed construction and Theorem~\ref{thm:pairs} at $L=1$. The proximal results use an actual minimizing map. The replay checks proof terms again in Lean's kernel and audits axiom dependencies. 

\paragraph{Contribution and disclosure.} Suhanraj Thirumal directed the project. OpenAI Codex generated the manuscript and carried out the mathematical investigation, proof discovery, formalization and automated checks. No human has checked and understood the mathematical contribution. The automated checks do not constitute human peer review. This work is distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\clearpage
\appendix
\section{Stability of the maximizing trajectories}\label{sec:stable}
Jones \cite[Part II, (E8)--(E13)]{Jones} gives square-root estimates for $\kappa=0$ on both strict branches and shows that uniformity fails near balance. We include positive curvature and balance itself. Work in normalized coordinates $x_*=0$, $e_i=\nabla f(x_i)/L$, so $g_i=h e_i$ in the preceding proofs. Define the deficit and a distance on sampled trajectories by
\[
 \Delta=R^2-\Gamma_N^{-2}\nn{e_N}^2,\qquad
 d((x,e),(y,w))=\max_{0\le i\le N}\max\{\nn{x_i-y_i},\nn{e_i-w_i}\}.
\]
The distance compares positions and gradients. The objectives may differ.

\begin{theorem}[Stability]\label{thm:stable}
Under the hypotheses of Proposition~\ref{prop:rigidity} every run is within $C\sqrt{\Delta}$ of an exact maximizing run in the same space with the same $N,h,L,\mu,R$. The constant depends only on $N,h,\kappa$ and is finite also at the switch. The exponent $1/2$ cannot be increased in dimension two. For fixed $N,\kappa$, as $h$ tends to $h_*$ from either strict branch, the best dimension-independent constant is of order $|h-h_*|^{-1/2}$.
\end{theorem}

\begin{proof}
Use the auxiliary balanced pair $(q,t)$ from Section~\ref{sec:transfer}, equal to $(p,\hr)$ or $(\hp,r)$, with both descriptions agreeing at the switch. Let $\omega$ be the smallest of the $N(N+1)$ positive multipliers in \eqref{eq:cert} for $(q,t)$, multiplied by $(q+r)/(q+t)$. The proof of Theorem~\ref{thm:main} retains the following nonnegative terms.
\begin{equation}\label{eq:retain}
 \Delta\ge R^2-\nn{x_0}^2 + q^{-N}\nn{x_N-e_N}^2
 +\frac{\omega}{h}\sum_{\substack{0\le i,j\le N\\i\ne j}} Q_{ij}^{q,t}.
\end{equation}
Indeed the factor $(q+r)/(q+t)$ comes from \eqref{eq:move} on the left and is one on the right. The terminal discrepancy follows from
$\nn{x_N}^2-\nn{e_N}^2\ge\nn{x_N-e_N}^2$ by cocoercivity. All omitted terms are nonnegative.

\emph{Strict branches.}
Write $\rho=p$ below the switch and $\rho=-r$ above it. By \eqref{eq:uppergap}--\eqref{eq:lowergap} on the forward adjacent edges,
\[
 \Delta\ge \chi\sum_{i=1}^N\nn{e_i-\rho e_{i-1}}^2,\qquad
 \chi=\frac{h\omega\,[(q-p)+(t-r)]}{(p+r)(q+t)}>0.
\]
In fact the corresponding $U_i$ or $V_i$ in unit-step coordinates is, up to sign, $h(e_i-\rho e_{i-1})$. Since $|\rho|\le1$, telescoping and Cauchy--Schwarz give
\begin{equation}\label{eq:eclose}
 \max_{0\le i\le N}\nn{e_i-w_i}\le K\sqrt{\Delta},
 \qquad w_i=\rho^i e_0,\qquad K=\sqrt{N/\chi}.
\end{equation}

\emph{At the switch.}
Here $q=p$ and $t=r$. Put $b=p+r$, $\epsilon^2=(1-\kappa)\Delta/\omega$, $\epsilon\ge0$, and
\[
 v_i=r e_{i-1}+e_i,\qquad u_i=p e_{i-1}-e_i\qquad(1\le i\le N).
\]
The four-point difference of \eqref{eq:q} gives
\[
 2h^2\ip{v_i}{u_j}
 =b\bigl(Q_{i-1,j}+Q_{i,j-1}-Q_{i-1,j-1}-Q_{ij}\bigr).
\]
Since $b/h=1-\kappa$ and every slack is between zero and $h\Delta/\omega$, \eqref{eq:retain} implies $|\ip{v_i}{u_j}|\le\epsilon^2$ for all $i,j$. Now
\[
 v_{i+1}-p v_i=-(u_{i+1}+r u_i).
\]
The squared norm of either side is at most $(1+p)(1+r)\epsilon^2\le4\epsilon^2$ by taking their inner product. Hence $v_i$ and $u_i$ differ from $p^{i-1}v_1$ and $(-r)^{i-1}u_1$ by at most $2(i-1)\epsilon$ each.

Choose orthogonal $v,u$ with $\nn{v_1-v}+\nn{u_1-u}\le\epsilon$. If $\nn{v_1}\le\epsilon$ replace $v_1$ by zero. Otherwise subtract the projection of $u_1$ onto $v_1$, whose norm is at most $\epsilon^2/\nn{v_1}$. The identities $b e_0=v_1+u_1$ and $b e_i=pv_i-r u_i$ for $i\ge1$ now give \eqref{eq:eclose} with
\[
 w_i=\frac{p^i v+(-r)^i u}{b},\qquad
 K=(2N+1/b)\sqrt{(1-\kappa)/\omega}.
\]

\emph{Recovering the radius.}
In both cases set $y_N=w_N$ and $y_i=w_N+h\sum_{j=i}^{N-1}w_j$. This is the trajectory of the appropriate example in Section~\ref{sec:eq} with radius $R'=\nn{y_0}$. In fact an initial gradient component $\xi$ with ratio $p$ corresponds to initial position $p^N a_N\xi$ and breakpoint $p^N\nn{\xi}$. A component with ratio $-r$ corresponds to the same initial position as gradient. From \eqref{eq:retain} and \eqref{eq:eclose},
\[
 \max_i\nn{x_i-y_i}\le D\sqrt\Delta,\qquad
 D=q^{N/2}+(1+hN)K,\qquad |R-R'|\le (1+D)\sqrt\Delta .
\]
The last inequality uses $0\le R-\nn{x_0}\le\sqrt\Delta$. Scale the example and its breakpoint to radius $R$. Positions and normalized gradients change by at most $|R-R'|$ since their norms are bounded by the initial radius. If $R'=0$, take any radius-$R$ maximizing example. Thus $C=1+2D$ suffices.

\emph{Sharpness of the exponent.}
On two orthogonal axes use a maximizing example of radius $\sqrt{R^2-\eta^2}$ and the quadratic $L\nu x^2/2$ started at $\eta\in(0,R)$, where $\kappa<\nu<1$ and $h\nu\ne1$. Then
\[
 \Delta=(1-\Gamma_N^{-2}\nu^2|1-h\nu|^{2N})\eta^2,\qquad
 \nn{x_N-e_N}=(1-\nu)|1-h\nu|^N\eta .
\]
The first coefficient is positive by \eqref{eq:retain}. Every maximizing run has $y_N=w_N$, so its distance is at least half the second expression.

\emph{Approach to the switch.}
For fixed $N,\kappa$, the function $F(p,r)=r^Na_N(p,r)$ satisfies $F_p<0<F_r$ near balance. Along the true pair the derivative in $h$ is $F_r-\kappa F_p>0$. Thus the implicit function theorem and the mean value theorem give $(q-p)+(t-r)\asymp |h-h_*|$. Here $\asymp$ denotes two-sided comparison by positive constants. All other factors in $\chi$ tend to positive limits, giving the asserted upper order.

For the lower order, start the \emph{other} scalar example at radius $R$ on each side. Its deficit is comparable to $R^2|h-h_*|$ by the same derivative test, since $F$ is the ratio of the two positive branches. Every exact maximizer satisfies $w_1=\rho w_0$. The other example has $\nn{e_1-\rho e_0}=b\nn{e_0}$, with $\nn{e_0}/R$ tending to a positive limit. Its distance from every maximizer is at least $b\nn{e_0}/(1+|\rho|)$, which gives the lower order.
\end{proof}

\paragraph{Verification.}
The Lean lemma \code{THG.near_modes} checks the implication from small directed slacks to an orthogonal approximation at the switch. Its gradients are $g_i=h e_i$, and its slack hypothesis is $0\le bQ_{ij}\le (h\epsilon)^2$. Apply \eqref{eq:retain} to obtain this hypothesis, and divide the conclusion by $h$ to recover \eqref{eq:eclose}. The deficit estimate, the radius adjustment and sharpness above are analytic arguments. The standalone tests in \code{src/stability_tests.py} check the identities on rational and algebraic runs, including samples on both sides of a rational switch.

\clearpage
\section{The comparison theorem for primitive schedules}\label{sec:primitive}
The comparison extends to the primitive schedules of Zhang and Jiang \cite{ZJ}.

In this appendix only, allow any $\kappa<1$ and use differentiable functions satisfying both first-order quadratic models with curvatures $\kappa L,L$, with a stationary point at $0$. Put $e_i=\nabla f(x_i)/L$, $\phi_i=(f(x_i)-f(0))/L$. For normalized steps $h_i\ge0$ with $p_i=1-\kappa h_i>0$, set
\[
 A_i=\prod_{j<i}p_j^{-1},\qquad
 \sigma=\sum_{i<N}h_i A_{i+1},\qquad a=1+\sigma,\qquad
 J_i=\nn{x_i}^2-2\phi_i-\frac{\nn{x_i-e_i}^2}{1-\kappa}.
\]
Thus $A_N=1+\kappa\sigma$ by telescoping. The quantity $J_i\ge0$ is the slack from the stationary point to $i$ for $f/L$, by \eqref{eq:q}. The definition of a primitive schedule \cite[Def.~2]{ZJ} is precisely the following inequality for every such run.
\begin{equation}\label{eq:primitive}
 \nn{x_0}^2\ge (1-\kappa)\sum_{i<N} h_i A_{i+1} J_i
    +A_N\nn{x_N}^2+2(1-\kappa)\sigma\phi_N+\sigma a\nn{e_N}^2 .
\end{equation}
In their notation $Q_{i,\star}=-LJ_i/2$. Multiply their (3.1) by $2/L$ and substitute the expression for $J_N$ in the term $\kappa\sigma J_N$. The discrepancy terms cancel.

\begin{proposition}\label{prop:primitive}
Let $N\ge1$. An admissible constant schedule $h$ is primitive if and only if
\[
              |1-h|^N\bigl(1+h S_N(1-\kappa h)\bigr)\le1 .
\]
For $0\le\kappa<1$ this is precisely $0\le h\le h_*$. For $\kappa<0$ the upper endpoint is the unique equality step in $(1,2)$.
\end{proposition}
\begin{proof}
The zero step gives equality. For $h>0$ we have $\sigma=h S_N(p)$ and $Q_{*i}=hJ_i$ in unit-step coordinates. The distance telescope in Section~\ref{sec:red} shows that the left side of \eqref{eq:primitive} minus its right side equals $\HH_N(p,r)/h$ \emph{exactly}. The quadratic example proves necessity by \eqref{eq:obstruction}.

To prove sufficiency also for $\kappa<0$, note that $p>0$ and the criterion implies $r<1$. If $r>0$ then $r<p$ since $p^Na_N(p,p)>1$ and $r^Na_N(p,r)$ increases in $r$ at fixed $p$. We can thus raise $r$ to balance at $\hr\in(0,\min(p,1))$ as in Section~\ref{sec:transfer}. Indeed $a_N(p,1)>1$ even when $p>1$. The history proof and \eqref{eq:move}--\eqref{eq:contraction} use only the two curvature bounds and yield $\HH_N(p,r)\ge0$. For $\kappa<0$ the test holds for $0<h\le1$ by $p>1-h$, and $h S_N(1-\kappa h)$ has derivative $Np^{-N-1}>0$. This proves the endpoint assertion.
\end{proof}

\begin{corollary}
For any primitive schedule with $0\le\kappa<1$, the attainable pairs are exactly \eqref{eq:region} with $a=1+\sigma$. In particular the exact final gradient norm is $LR/(1+\sigma)$.
\end{corollary}
\begin{proof}
Drop the sum of $J_i$ in \eqref{eq:primitive}. Since $A_N=1+\kappa\sigma$, \eqref{eq:budget} and the scalar comparison follow as before. For the converse, set $\sigma_N=0$ and $\sigma_i=(h_i+\sigma_{i+1})/p_i$ backward, so $\sigma_0=\sigma$. On $f_{1,\tau}$ with $\tau=s-\beta z$ we have $x_i=z+(1+\sigma_i)s$ and $e_i=(1+\kappa\sigma_i)s$ by substitution. These iterates give the required pair.
\end{proof}

For example, at $\kappa=1/4$ the one-step schedule $52/45$ is primitive by Proposition~\ref{prop:primitive}, with $\sigma=13/8$. Joining two such blocks by \cite[Thm.~3.6]{ZJ} gives $(52/45,53/32,52/45)$ with $\sigma=19/2$. Its terminal region for $R=1$ is exactly that of three steps of $4/3$ in Figure~2. The standalone \code{src/primitive_check.py} verifies \eqref{eq:primitive} for this nonconstant example by seven weighted interpolation inequalities and two squares.

\clearpage
\section{Where a maximizing run determines the objective}\label{sec:extensions}
Fix an attaining run, including its gradients, under the hypotheses of Proposition~\ref{prop:rigidity}. Take $x_*=0$, $f_*=0$ and normalize $L=1$. Jones \cite[Part II]{Jones} obtains agreement on segments on the strict branches at $\kappa=0$. At a mixed equality case the forced set has interior in the plane of the run. For general smooth convex data the largest interpolant is classical \cite[Rem.~2]{THG}, \cite[Thm.~2.4]{ALM}. Here we compute both extremal interpolants and their separation.

Remove the lower curvature by writing
\[
 f(x)=\tfrac{\kappa}{2}\nn{x}^2+(1-\kappa)g(x),\qquad
 u_i=\nabla g(x_i),\qquad y_i=x_i-u_i .
\]
The two quadratic models show that $g$ ranges over convex functions of upper curvature one. In particular it obeys \eqref{eq:q} with $m=0$, $h=1$. Write $d$ for the final position in the first mode and $w$ for the initial position in the second. Proposition~\ref{prop:rigidity} gives
\begin{equation}\label{eq:fixed}
 d\perp w,\quad u_i=d+(-r)^i w,\qquad y_i=(a_{N-i}-1)d,\qquad
 g(x_i)=\ip{d}{y_i}+\tfrac12\nn{u_i}^2 .
\end{equation}
If $d=0$ read $y_i=0$, even if $a_{N-i}$ is undefined. These identities follow by evaluating the orthogonal example, using the fixed sample values. Include $u_*=y_*=0$. Put
\[
 D=[d-rw,d+w],\qquad K=\operatorname{conv}(\{0\}\cup D),\qquad Y=[0,y_0],
\]
where brackets denote line segments. The convex hulls of all $u_i$ and $y_i$, including the minimizer, are respectively $K$ and $Y$. Indeed $w\ne0$ implies $0<r<1$. Also $d\in K$ and $\ip{d-z}{y}\ge0$ for $z\in K$, $y\in Y$.

\begin{theorem}[Extremal extensions]\label{thm:extensions}
Define
\[
 g_-(x)=\max_{z\in K}\{\ip{z}{x}-\tfrac12\nn{z}^2\},\qquad
 g_+(x)=\min_{y\in Y}\{\ip{d}{y}+\tfrac12\nn{x-y}^2\}.
\]
Both functions realize the prescribed data \eqref{eq:fixed}. A convex $g$ of upper curvature one realizes the data, including the minimizer, if and only if $g_-\le g\le g_+$ everywhere. Put
\begin{equation}\label{eq:polygon}
           \Omega=K\cup(D+Y)=K+Y,\qquad \delta(x)=\operatorname{dist}(x,\Omega).
\end{equation}
At any $x$ the possible values form the interval $[g_-(x),g_+(x)]$ of length $\delta(x)^2/2$. The possible gradients have diameter $\delta(x)$, attained by the same two functions. Thus both quantities are fixed precisely on $\Omega$. In the original units the respective widths for $f$ are $(L-\mu)\delta(x)^2/2$ and $(L-\mu)\delta(x)$.
\end{theorem}
\begin{proof}
For any realization put $u=\nabla g(x)$. Interpolation between $x$ and all the samples in both directions gives
\begin{equation}\label{eq:squeeze}
 \tfrac12\nn{u}^2+\ip{z}{x-u}\le g(x)\le
 \ip{u}{x}-\tfrac12\nn{u}^2+\ip{d-u}{y},
 \qquad z\in K,\ y\in Y .
\end{equation}
Indeed the left inequality at $z=u_i$ uses $g(x_i)=\ip{u_i}{x_i}-\nn{u_i}^2/2$, and the right at $y=y_i$ uses \eqref{eq:fixed}. Extend each by linearity. Subtract $\nn{u-z}^2/2$ on the left and add $\nn{x-y-u}^2/2$ on the right to obtain $g_-\le g\le g_+$.

\newpage
For a compact convex set $C$ put $\sigma_C(v)=\max_{z\in C}\ip{z}{v}$. The two functions are the unit Moreau envelopes of $\sigma_K$ and $\ip{d}{\cdot}+\iota_Y$, respectively, where $\iota_Y$ is zero on $Y$ and $+\infty$ elsewhere. Indeed for $z=\Pi_K x$, the nearest point of $K$ to $x$, one has $\sigma_K(x-z)=\ip{z}{x-z}$ by the projection inequality. Thus $z\in\partial\sigma_K(x-z)$, giving the first formula. The second follows from the definition. Section~\ref{sec:proximal} gives convexity, unit smoothness and
\[
 \nabla g_-(x)=\Pi_K x,\qquad \nabla g_+(x)=x-\Pi_Y(x-d).
\]

The difference of the two expressions under the extrema is
\begin{equation}\label{eq:separate}
 \ip{d}{y}+\tfrac12\nn{x-y}^2-\ip{z}{x}+\tfrac12\nn{z}^2
       =\tfrac12\nn{x-y-z}^2+\ip{d-z}{y}\ge0 .
\end{equation}
For every sample, including the minimizer, $(z,y)=(u_i,y_i)$ gives zero with the prescribed value. The optimizers are unique, so both gradients equal $u_i$. Any differentiable function between the two envelopes has the same values and gradients at their contact points.

To see \eqref{eq:polygon}, write $z=\lambda v$ with $v\in D$, $0\le\lambda\le1$, and $y=s d\in Y$, $s\ge0$. If $\lambda+s\le1$ then $z+y\in K$. Otherwise
\[
 z+y=\bigl(\lambda v+(1-\lambda)d\bigr)+(\lambda+s-1)d\in D+Y .
\]
The reverse inclusion is immediate. Moreover every point of $\Omega$ admits a decomposition with $\ip{d-z}{y}=0$ by taking $y=0$ or $z\in D$. Minimizing \eqref{eq:separate} over $y,z$ therefore gives exactly $\delta(x)^2/2$. Convex combinations attain all intermediate values.

At the optimizing $z,y$ we have $\nn{x-y-z}=\delta(x)$, which is the gradient separation. For any realization, let $c=\Pi_\Omega x$ and write $u_c$ for the common gradient at $c$. By cocoercivity, $\nn{\nabla g(x)-u_c}^2\le\ip{\nabla g(x)-u_c}{x-c}$. Thus all gradients belong to the ball of center $u_c+(x-c)/2$ and radius $\delta(x)/2$.
\end{proof}

\noindent\begin{minipage}{0.49\linewidth}
\centering% The exact normalized coordinates of Figure 3. One unit is the same on both axes.
\begin{tikzpicture}[x=4.37cm,y=4.37cm,font=\footnotesize]
\definecolor{copper}{HTML}{B45525}
\coordinate (O) at (0,0);
\coordinate (B) at ({4/15},{3/5});
\coordinate (C) at ({4/15},{-1/5});
\coordinate (A) at ({4/5},{3/5});
\coordinate (D) at ({4/5},{-1/5});
\coordinate (T) at ({4/15},0);
\fill[accent!18] (O)--(B)--(C)--cycle;
\fill[copper!11] (B)--(A)--(D)--(C)--cycle;
\draw[ink!36,->] (-.045,0)--(.92,0);
\draw[ink!36,->] (0,-.255)--(0,.69);
\draw[accent,line width=.85pt] (O)--(B)--(C)--cycle;
\draw[copper,line width=.85pt] (B)--(A)--(D)--(C);
\draw[ink!80,dashed] (O)--(A);
\draw[ink!80,dashed,->] (A)--(.281,-.179);
\node[accent] at (.163,.204) {$K$};
\node[copper] at (.643,.114) {$D+Y$};
\fill[ink] (A) circle (1.9pt) node[above right] {$x_0$};
\fill[ink] (C) circle (1.9pt) node[below] {$x_1$};
\fill[ink] (O) circle (1.6pt) node[below left] {$0$};
\fill[accent] (B) circle (1.45pt) node[above] {$u_0$};
\fill[accent] (T) circle (1.45pt) node[below right] {$d$};
\end{tikzpicture}

\end{minipage}\hfill
\begin{minipage}{0.488\linewidth}
\small\raggedright\textbf{Figure 3.} This maximizing step at $N=1$, $\kappa=1/4$, $h=4/3$, $R=1$ fixes $f$ and $\nabla f$ throughout the shaded polygon for $x_*=0$, $f_*=0$. Here $d=(4/15,0)$ and $w=(0,3/5)$. The convex hull of $0,x_0,x_1$ is strictly smaller. Outside the polygon both the value and gradient can vary.
\end{minipage}

\begin{corollary}[One additional evaluation]\label{cor:extra}
A pair $(t,u)$ occurs as $(g(x),\nabla g(x))$ at a prescribed $x$ with the given run if and only if
\[
 \tfrac12\nn{u}^2+\sigma_K(x-u)
 \le t\le
 \ip{u}{x}-\tfrac12\nn{u}^2-\sigma_Y(u-d).
\]
\end{corollary}
\begin{proof}
Necessity is \eqref{eq:squeeze}. For sufficiency take the unit Moreau envelope of
\[
 \psi(v)=\max\{\sigma_K(v),\ t-\tfrac12\nn{u}^2+\ip{u}{v-(x-u)}\}.
\]
The inequalities make the affine term active at $x-u$ and the support term active at every $y_i$, including $y_*=0$. At $y_i$, the linear piece with slope $u_i$ is active since $\ip{u_i}{y_i}=\ip{d}{y_i}$. Hence $u\in\partial\psi(x-u)$ and $u_i\in\partial\psi(y_i)$. Proximal optimality gives all the values and gradients claimed.
\end{proof}

\clearpage
\section{Finite smoothness and the effective domain}\label{sec:domain}
For completeness, we give the equivalence used in Section~\ref{sec:target}. Work on $\R^d$ with finite $L>0$, a proper closed convex function $f$, a minimizer $s$, and the condition
\[
 \nn{u-v}\le L\nn{x-y}\quad
 (u\in\partial f(x),\ v\in\partial f(y))
\]
from \cite[Def.~1]{THG}. The condition implies at most one subgradient at each point. We check existence everywhere as well.

Put $c=3L$. For each $x$ choose a minimizer $Px$ of
$f(y)+c\nn{y-x}^2/2$. It exists by lower semicontinuity and coercivity, since $f$ is bounded below by $f(s)$. For any $y$ in the effective domain and $t\in(0,1]$, test optimality against $Px+t(y-Px)$, bound its function value by convexity and divide by $t$. This gives
\[
 f(y)\ge f(Px)+\ip{c(x-Px)}{y-Px}-\tfrac{ct}{2}\nn{y-Px}^2 .
\]
Letting $t$ go to zero shows $c(x-Px)\in\partial f(Px)$.

For any prescribed $a\in\R^d$ put $Tx=a+x-Px$. The assumption on the subgradients implies
\[
 3\nn{Tx-Ty}\le\nn{Px-Py}
 \le\nn{x-y}+\nn{Tx-Ty}.
\]
Thus $T$ is a contraction of ratio at most $1/2$. At its fixed point $x$ we have $Px=a$. Consequently $f$ is finite at every $a$ and has a subgradient there. The two supporting inequalities give
\[
 0\le f(y)-f(x)-\ip{u}{y-x}\le\ip{v-u}{y-x}\le L\nn{y-x}^2,
\]
so $f$ is differentiable with $L$-Lipschitz gradient. Conversely, for an everywhere differentiable convex function the subdifferential is the singleton containing its gradient, and continuity gives a closed epigraph. The remaining strong convexity condition in \cite[Def.~1]{THG} is precisely convexity after subtracting $\mu\nn{\cdot}^2/2$. This establishes equivalence with the class used here under the initial condition.
\end{document}